\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs}
\usepackage[textwidth=155mm,textheight=241mm,centering,headheight=14pt,headsep=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{15,76,94}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Irreducibility of Euler polynomials and their power substitutions}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\half}{\tfrac12}
\newcommand{\eps}{\varepsilon}

\newcommand{\doit}[2]{\href{https://doi.org/#1}{#2}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\dist}{dist}
\title[Irreducibility of Euler polynomials]{Irreducibility of Euler polynomials\\ and their power substitutions}
\author{Khai-Hoan Nguyen-Dang}
\date{}
\begin{document}
\begin{abstract}
We prove that the quotient of the ordinary Euler polynomial $E_n$
by its rational linear factors is irreducible over $\Q$ for every
$n\ge3$ except $n=5$, when the quotient is $(X^2-X-1)^2$.
The same conclusion holds after every substitution $X\mapsto\pm X^r$, $r\ge1$. We also determine all multiplicative relations among the resulting conjugate units. Finally, we prove the same irreducibility under signed power substitutions for $(E_n(X)-E_n(0))/X^2$ in every odd degree
$n\ge3$. This gives the factorization of the two polynomial constituents of alternating power sums.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The ordinary Euler polynomials are defined by
\[
 \frac{2e^{Xt}}{e^t+1}=\sum_{n\ge0}E_n(X)\frac{t^n}{n!}.
\]
Their difference equation, reflection symmetry and derivative formula
follow at once from the generating function.
\begin{equation}\label{eq:id}
 E_n(X+1)+E_n(X)=2X^n,\quad
 E_n(1-X)=(-1)^nE_n(X),\quad E_n'=nE_{n-1}
 \quad(n\ge1).
\end{equation}
In particular, $E_n$ vanishes at $1/2$ for odd $n$, and at $0$ and $1$
for positive even $n$. For $n\ge3$ put
\begin{equation}\label{eq:Q}
 Q_n(X)=
 \begin{cases}
 E_n(X)/(X-\half),&n\text{ odd},\\
 E_n(X)/(X(X-1)),&n\text{ even}.
 \end{cases}
\end{equation}
The question is whether the remaining zeros form a single Galois
orbit, with each zero occurring once.

\begin{main}\label{thm:A}
For $n\ge3$, the polynomial $Q_n$ is irreducible over $\Q$ unless
$n=5$. In that degree $Q_5=Q_4^2=(X^2-X-1)^2$.
\end{main}

Carlitz \cite{Carlitz} proved irreducibility of $Q_p$ for primes
$p\equiv3\pmod4$ and recorded the factorization in degree five.
Dilcher \cite[pp.~73--74]{DilcherJNT} recovered the prime case from
a theorem on generalized Bernoulli polynomials associated with odd
quadratic characters. Brillhart \cite{Brillhart,BrillhartMod}
studied rational and multiple zeros and the reductions at primes.
He showed that \eqref{eq:Q} removes every rational zero and that
$E_5$ alone has a multiple zero \cite[p.~181]{Howard}.
Howard \cite[Section~4]{Howard} also excluded several classes of
quadratic zeros. Theorem~\ref{thm:A} proves the
conjecture recorded in the last paragraph of Ponton's
Remark~81 \cite[p.~37]{Ponton}.

An irreducible polynomial can split after $X$ is replaced by $X^r$.
The quotients in Theorem~\ref{thm:A} retain their factorization
even when a sign is allowed.

\begin{main}\label{thm:B}
Let $n\ge3$, $r\ge1$, and $\eps\in\{1,-1\}$. Then
$Q_n(\eps X^r)$ is irreducible over $\Q$ if and only if $n\ne5$.
Over an imaginary quadratic field $k$ the only additional exception is
$n=6$, $k=\Q(\sqrt{-3})$.
\end{main}

Thus the irreducible factors of $E_n(X^r)$ over $\Q$ are known
with their multiplicities. In odd degree the removed factor
$X^r-1/2$ is irreducible by Eisenstein's criterion applied to its
reciprocal. In even degree one removes $X^r\prod_{j\mid r}\Phi_j(X)$,
where $\Phi_j$ denotes the $j$th cyclotomic polynomial. In degree
five the remaining factor is $Q_4(X^r)$ with multiplicity two.
The same descriptions apply in degrees one and two with quotient one.

\subsection*{Alternating sums}
Euler polynomials play the same role in alternating sums as Bernoulli
polynomials do in ordinary sums. This is the polynomial case of
Euler--Boole summation \cite{Boole}. Indeed, the first identity
in \eqref{eq:id} telescopes to give
\begin{equation}\label{eq:sum}
 \sum_{j=0}^{M}(-1)^j j^n
 =\tfrac12\bigl(E_n(0)+(-1)^M E_n(M+1)\bigr)\qquad(n\ge1).
\end{equation}
For even $n$ the constant term $E_n(0)$ vanishes, and
Theorem~\ref{thm:A} applies directly. For odd $n\ge3$ the relevant
polynomial $E_n(X)-E_n(0)$ has a double zero at zero.

\begin{main}\label{thm:C}
For odd $n\ge3$ put
\[
              F_n(X)=\frac{E_n(X)-E_n(0)}{X^2}.
\]
Then $F_n(\eps X^r)$ is irreducible over $\Q$ for every $r\ge1$
and $\eps\in\{1,-1\}$.
\end{main}

Together, Theorems~\ref{thm:A} and~\ref{thm:C} settle the question
of Lucian \cite{Lucian} for both parities of $M$ and all $n\ge3$.
For $n\ge4$ the reduced factors of the two constituents remain irreducible
even after $N\mapsto\pm X^r$, where $M=2N$ or $2N+1$
(Theorem~\ref{thm:AB}). The multiplicity of zeros of
$E_n(X)-a$ has also been studied in connection with Diophantine
equations \cite{Rakaczki,Kreso,Gyory}. For a recent treatment of
coincidences among complex critical values see \cite{Zhan}.
We give a short determination of the rational critical values
as a consequence of Theorem~\ref{thm:A}.

\subsection*{From zeros to factors}
The real zeros of $E_n$ have been studied by Howard \cite{Howard} and
Delange \cite{Delange}. For complex zeros and asymptotic results
see Dilcher \cite{DilcherJAT,DilcherMem}, Boyer and Goh \cite{Boyer},
and the survey in \cite[Sections~24.11--24.12]{DLMF}.
Our first argument needs a precise estimate for just one zero. To see why,
write $d=\deg Q_n$ and set
\begin{equation}\label{eq:U}
 U_n(X)=
 \begin{cases}
  2^d Q_n((3-X)/2),&n\text{ odd},\\
  Q_n(2-X),&n\text{ even}.
 \end{cases}
\end{equation}
This polynomial is monic and integral, with $U_n(0)=1$.
Every monic rational factor therefore has constant term $\pm1$.
In odd degree, apart from the exception, exactly one zero lies
in the closed unit disk. Every nonconstant rational factor must contain it.
This is the root argument underlying Perron's criterion
\cite{Perron}, applied to the reciprocal polynomial.

In even degree the unit disk need not isolate a single zero.
The useful fact for $n\ge12$ is that the smallest zero in modulus,
multiplied by \emph{any} $d/2-1$ other zeros, still has modulus
less than one. Its minimal polynomial must have degree greater than
$d/2$. Reflection then forces the reflected zero into the same factor.
Evaluating at zero and its reflection excludes a complementary factor.
The same product estimate determines the multiplicative relations
among the conjugate units using only transitivity of the Galois action.

The two-point criterion of Bonciocat et al.\ \cite[Theorem~1.2]{BBC}
compares ratios of distances and requires $0<|f(a)|<|f(b)|$.
For even $n\ge12$ we have $U_n(0)=U_n(3)=1$. Once the degree bound
places the exceptional pair in one factor, the product of distances
$|v|\,|3-v|$ exceeds one at every remaining zero $v$.
For power substitutions we combine reflection with a classical
congruence modulo $p^2$. Suppose $n\ne5$ and a zero of $Q_n$ is a
$p$th power in its own field for some odd prime $p$.
We show that $((1-X)^p-(1-X^p))/p$ vanishes modulo $p$ at every
residue root of $Q_n$ whose multiplicity is prime to $p$
(Lemma~\ref{lem:obstruction}).

\subsection*{Organization}
Sections~\ref{sec:bounds} and~\ref{sec:A} prove Theorem~\ref{thm:A}.
Section~\ref{sec:local} uses reflection to derive a necessary congruence
for a root to be a $p$th power in its own field.
Section~\ref{sec:B} combines it with a norm estimate and a
primitive divisor argument to prove Theorem~\ref{thm:B} over $\Q$.
Section~\ref{sec:units} treats $U_n(\pm X^r)$ and the relations among the
roots of $U_n$. Section~\ref{sec:fields} settles the quadratic-field
cases and classifies divisibility between products of $E_n(\pm X^r)$.
In Section~\ref{sec:alternating}, two zeros of $F_n$ lie close
to the same point for large $n$. We use Jensen's formula to show
that a rational factorization cannot separate them.
The two finite computations used for $U_n(\pm X^r)$ and $F_n$ are
specified in Appendix~\ref{app:finite}.

\section{An integral polynomial and its smallest zero}\label{sec:bounds}

Write $d=d_n=2\lfloor(n-1)/2\rfloor$ and put
\[
 C_n(Y)=2^nE_n((1+Y)/2),\qquad
 c_n=\begin{cases}4,&n\text{ odd},\\3,&n\text{ even}.\end{cases}
\]
A zero $x$ of $Q_n$ corresponds to $u=3-2x$ in odd degree
and $u=2-x$ in even degree. In either case reflection in $x=1/2$
becomes $u\mapsto c_n-u$.

\begin{lemma}\label{lem:integral}
The polynomials $C_n$ and $U_n$ are monic and integral. We have
\[
 U_n(c_n-X)=U_n(X),\qquad U_n(0)=U_n(c_n)=1 .
\]
For positive even $m$, $E_m\in\Z[X]$ and $mE_{m-1}(0)$ is odd.
\end{lemma}
\begin{proof}
The exponential generating function of $C_n$ is $e^{Yt}/\cosh t$.
Multiplication by $\cosh t$ gives integrality by induction, so
$E_n\in\Z[1/2][X]$. For odd $n$ we have $U_n=C_n(X-2)/(X-2)$,
and $C_n(2)=2$ by \eqref{eq:id} at $X=1/2$.

For even $m$, the expansion $E_m(X)=\sum_j\binom mj E_{m-j}(0)X^j$
shows that only odd powers occur below $X^m$. Compare coefficients
of $X^{2j}$ in the shift identity, starting at $2j=m-2$ and descending
to zero. Once the higher coefficients are integral, so is
$(2j+1)[X^{2j+1}]E_m$. The odd multiplier cancels because all
denominators are powers of two. Moreover
$E_m'(1)\equiv E_m(1)-1\equiv1\pmod2$, by the same shape, and
$E_m'(0)=-E_m'(1)$. Monic division and $E_m(2)=2$ now give
the even case. The symmetry follows from \eqref{eq:id}.
\end{proof}

\subsection*{Coefficient estimates}
Define $a_{2j}$ and $b_{2j+1}$ by
\[
 \sec(t/2)=\sum_{j\ge0}a_{2j}t^{2j},\qquad
 \tan(t/2)=\sum_{j\ge0}b_{2j+1}t^{2j+1}.
\]
\begin{lemma}\label{lem:coeff}
The coefficients are positive, and for $j\ge1$ one has
\[
 \frac1{12}\le\frac{a_{2j}}{a_{2j-2}}\le\frac18,\qquad
 \frac{b_{2j+1}}{b_{2j-1}}\ge\frac1{12}.
\]
For even $m\ge4$ we also have $b_{m-1}<5/\pi^m$.
\end{lemma}
\begin{proof}
Write $\beta(s)=\sum_{k\ge0}(-1)^k(2k+1)^{-s}$ and
$\lambda(s)=\sum_{k\ge0}(2k+1)^{-s}$ in their ranges of convergence.
The Fourier expansions of the Euler polynomials at $1/2$ and $0$
\cite[(24.8.4)--(24.8.5)]{DLMF} give, with $a_0=1$ taken directly,
\begin{equation}\label{eq:Fourier}
 a_{2j}=\frac{4\beta(2j+1)}{\pi^{2j+1}}\quad(j\ge1),\qquad
 b_{2j+1}=\frac{4\lambda(2j+2)}{\pi^{2j+2}}\quad(j\ge0).
\end{equation}
Indeed the corresponding generating functions are
$\operatorname{sech}(t/2)$ and $1-\tanh(t/2)$.
For $s\ge3$ we have $26/27\le\beta(s)\le1$ by alternation.
For $s\ge4$, integral comparison gives
$1<\lambda(s)\le1+1/(2(s-1))\le7/6$.
These bounds give the asserted ratios for $j\ge2$.
For $j=1$ the ratios are $1/8$ and $1/12$.
\end{proof}

Set $H_n(z)=E_n(1/2+z)$ for odd $n$ and $H_n(z)=E_n(z)$ for
even $n$. For $D_n=|H_n'(0)|$ we obtain
\begin{equation}\label{eq:D}
 D_n=\begin{cases}
 n!a_{n-1},&n\text{ odd},\\ n!b_{n-1},&n\text{ even},
 \end{cases}
 \qquad
 D_{n+2}\ge\frac{(n+2)(n+1)}{12}D_n.
\end{equation}
Apart from $z^n$ when $n$ is even, $H_n$ has only odd powers.
By Lemma~\ref{lem:coeff} and the Appell expansion,
\[
 \big|[z^{2j+1}]H_n(z)\big|\le D_n\frac{12^j}{(2j+1)!}.
\]

\begin{lemma}\label{lem:disk}
For odd $n\ge9$ the polynomial $U_n$ has exactly one zero in
$|X|\le1$. For even $n\ge12$ it has exactly one zero in
$|X|\le1/2$. The counts include multiplicity, and neither
boundary circle contains a zero.
\end{lemma}
\begin{proof}
On $|z|=1/2$ the sum of the odd terms beyond the linear term
is bounded in modulus by
\[
 D_n|z|\sum_{j\ge1}\frac{3^j}{(2j+1)!}
 \le D_n|z|\left(\frac12+\frac{3/40}{1-1/14}\right)
 <\frac35D_n|z|.
\]
In odd degree use $E_n(3/2+z)=2(1/2+z)^n-H_n(z)$.
The first term is at most $2<D_n/5$ in modulus by
$D_9=12465/256$ and \eqref{eq:D}.
In even degree two shifts give
\[
 E_n(2+z)=\bigl(H_n(z)-z^n\bigr)+2(1+z)^n-z^n.
\]
The last two terms have combined modulus at most
$2(3/2)^n+2^{-n}<D_n/5$. This holds at $n=12$ since $D_{12}=2073$,
and the left side grows by a factor at most $9/4$ when $n$ increases
by two. In both cases the linear term from $H_n$ dominates.
Rouch\'e's theorem gives one zero. Under \eqref{eq:U} the new variable
is $X=-2z$ in odd degree and $X=-z$ in even degree.
None of the factors removed in \eqref{eq:Q} vanishes in these disks.
\end{proof}

\begin{lemma}\label{lem:product}
Every zero $x$ of $E_n$, $n\ge2$, satisfies
\begin{equation}\label{eq:radius}
 |x-1/2|\le\sqrt{n(n-1)/8}.
\end{equation}
For even $n\ge12$ let $u_1$ be the zero in Lemma~\ref{lem:disk} and
put $R_n=3/2+\sqrt{n(n-1)/8}$. Then
\begin{equation}\label{eq:small}
 \max_{U_n(u)=0}|u|\le R_n,\qquad |u_1|R_n^{d/2-1}<1.
\end{equation}
\end{lemma}
\begin{proof}
Let $\eta=n\bmod 2$. Up to sign, $E_n(1/2+z)/z^\eta$ is a
polynomial in $-z^2$ with positive coefficients
$n!a_{n-j}/j!$, $j=\eta,\eta+2,\ldots,n$.
The ratio of each coefficient to the next is at most
$(j+2)(j+1)/8\le n(n-1)/8$.
This proves \eqref{eq:radius} by the Enestr\"om--Kakeya bound.
Indeed, scaling the variable by the largest ratio makes the
coefficients nondecreasing, after which multiplication by $1-X$
makes the highest term dominant for $|X|>1$.

Now let $n\ge12$ be even, so $u=2-x$. The double shift gives
$2Q_n'(2)=H_n'(0)+2n-3$. Since $Q_n(2)=1$, logarithmic
differentiation yields $Q_n'(2)=\sum_u 1/u$, counting multiplicity.
All but one summand have modulus less than two. Thus
\[
 |u_1|^{-1}\ge |Q_n'(2)|-2(n-3)>D_n/2-3n .
\]
It remains to show $R_n^{n/2-2}<D_n/2-3n$. For $n=12$ use
$R_{12}<28/5$ and $(28/5)^4<2073/2-36$. For the induction,
$R_n/n$ decreases for $n\ge2$ by differentiation, and $eR_n<n+4$
since $e<\sqrt8$ and $\sqrt{n(n-1)}<n-1/2$. Hence
\[
 \frac{R_{n+2}^{n/2-1}}{R_n^{n/2-2}}
 \le R_n\left(1+\frac2n\right)^{n/2-1}
 <\frac{enR_n}{n+2}<n+2.
\]
By \eqref{eq:D}, $D_{n+2}/D_n\ge(n+2)(n+1)/12>n+2$ for $n\ge12$,
so $D_n/2-3n$ grows by a factor greater than $n+2$ as well.
\end{proof}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:A}

It suffices to prove irreducibility of $U_n$. By Gauss's lemma and
Lemma~\ref{lem:integral}, every monic rational factor $A$ of $U_n$
is integral and satisfies
\begin{equation}\label{eq:units}
                    |A(0)|=|A(c_n)|=1.
\end{equation}

\subsection*{Odd degrees}
A nonconstant factor must have a zero in the closed unit disk,
since otherwise the product of the moduli of its zeros exceeds one.
Lemma~\ref{lem:disk} therefore settles odd $n\ge9$. The same disk
count holds for $n=3,7$, since the linear term dominates on $|X|=1$
in each of
\[
 U_3=1-4X+X^2,\qquad
 U_7=1-220X-89X^2+8X^3+39X^4-12X^5+X^6 .
\]
Direct expansion gives $Q_5=(X^2-X-1)^2$.

\subsection*{Even degrees}
Let $n\ge12$, and let $A$ be the monic minimal polynomial of the
zero $u_1$ in Lemma~\ref{lem:product}. If $\deg A\le d/2$, then
\[
                1=|A(0)|\le |u_1|R_n^{d/2-1}<1 .
\]
Thus $\deg A>d/2$. The reflected polynomial
$(-1)^{\deg A}A(3-X)$ is also an irreducible factor of $U_n$.
The two factors coincide by degree, so $A$ contains both $u_1$
and $3-u_1$.

Put $B=U_n/A$. By Lemma~\ref{lem:disk} and reflection, every zero
$v$ of $B$ satisfies $|v|>1/2$ and $|3-v|>1/2$. The two distances
sum to at least three. If the smaller is $s\le3/2$, their product
is at least $s(3-s)>5/4$, and otherwise both exceed $3/2$.
A nonconstant $B$ would therefore give
\[
           1=|B(0)B(3)|=\prod_{B(v)=0}|v|\,|3-v|>1.
\]
This proves irreducibility in every even degree at least twelve.

\subsection*{Small even degrees}
Put $t=X(X-1)-2$. Direct expansion gives $Q_n(X)=L_n(t)$
and $U_n(X)=L_n(X(X-3))$ with the following data.
\begin{equation}\label{eq:low}
\begin{array}{cl r}
\toprule
 n & L_n(t) & \displaystyle\prod_{L_n(\theta)=0}(9+4\theta)\\
\midrule
4&t+1&5\\
6&t^2+t+1&61\\
8&t^3+5t+1&1385\\
10&t^4-2t^3+19t^2-23t+1&50521\\
\bottomrule
\end{array}
\end{equation}
The first three polynomials are irreducible by inspection or
the rational-root test. For the last,
$L_{10}(t-2)=t^4-10t^3+55t^2-155t+155$ is Eisenstein at five.
The norm of $9+4\theta$ from $\Q(\theta)$ is given in the last
column, and is never a square. Thus $X^2-X-2-\theta$ has nonsquare
discriminant over $\Q(\theta)$. A root has degree $2\deg L_n$ over
$\Q$, completing the proof of Theorem~\ref{thm:A}.\hfill$\square$

\subsection*{Consequences for zeros}
We collect three facts used below. The common-zero assertion
answers the question raised in \cite{Zeros} for the reduced polynomials.

\begin{corollary}\label{cor:zeros}
\begin{enumerate}
\item For $n\ge3$ other than $6$, $Q_n$ has a real zero greater
than one and a negative real zero.
\item For distinct $j,k\ge3$, the polynomials $Q_j,Q_k$ are coprime
unless $\{j,k\}=\{4,5\}$. In that case their monic gcd is $X^2-X-1$.
\item For $n\ge7$ the rational critical values of $E_n$ are
$\pm E_n(0)$ for odd $n$ and $E_n(1/2)$ for even $n$.
Each corresponding fiber contains precisely one double zero
and all its other zeros are simple.
\end{enumerate}
\end{corollary}
\begin{proof}
The isolated zeros of $U_n$ above are real by uniqueness.
They yield $x>1$ under \eqref{eq:U}. For $n=4,8,10$, use
a real zero of $L_n$ in $[-1,1]$, and for $n=5$ use $Q_5=Q_4^2$.
Reflection gives the negative zero.

The pairs involving degree five follow from $Q_5=Q_4^2$ and
$Q_3=X^2-X-1/2\ne Q_4$. Otherwise a common zero would force equality
of the two monic irreducibles. Equal degrees require the indices
$2h-1,2h$ for some $h\ge2$. Write $V=X(X-1)$ and $Q$ for the
common quotient. The identity $E_{2h}'=2hE_{2h-1}$ gives
$VQ'=(h-1)V'Q$, so $Q/V^{h-1}$ is constant. Monicity now gives
$Q=V^{h-1}$, contrary to $Q_{2h}(2)=1$.

Finally, if $a\in\Q$ and $E_n-a$ has a nonrational multiple zero,
then $Q_{n-1}^2$ divides $E_n-a$ by Theorem~\ref{thm:A}.
But $2\deg Q_{n-1}>n$ for $n\ge7$. The rational zeros of
$E_{n-1}$ are simple by the same theorem and \eqref{eq:Q}.
Evaluating $E_n$ at them proves the last assertion.
\end{proof}

For the Genocchi polynomials $G_j=jE_{j-1}$, part~(2) recovers
Horadam's conclusion \cite[Section~4]{Horadam} on the factor $X^2-X-1$.
Its multiplicity is one in $G_5$, two in $G_6$, and zero for every
other $j\ge1$.

\section{Detecting powers in the root field}\label{sec:local}

Let $P$ be monic and irreducible over a field $k$ of characteristic
zero, let $y$ be a nonzero root, and set $K=k(y)$. If $v^r=y$,
then $k(v)$ contains $K$. Comparing degrees in this tower shows
that $P(X^r)$ is irreducible over $k$ precisely when $X^r-y$ is
irreducible over $K$. For $r\ge2$, the binomial criterion
\cite[Chapter~VI, Theorem~9.1]{Lang} gives the equivalent conditions
\begin{equation}\label{eq:capelli}
 y\notin K^p\quad(p\mid r,\ p\text{ prime}),\qquad
 y\notin-4K^4\quad\text{if }4\mid r.
\end{equation}
Here $K^j=\{z^j:z\in K\}$. Excluding squares of both signs excludes
the fourth-power obstruction as well.

The next lemma addresses a difficulty with an ordinary reduction
modulo $p$. Raising roots to the $p$th power leaves every monic
polynomial over $\F_p$ unchanged. A $p$th root in the same number
field forces an extra digit of agreement. In the presence of a
reflection this restricts the number of distinct residue roots
even at primes of bad reduction.

Write $v_p$ for the valuation normalized by $v_p(p)=1$, with
$v_p(0)=+\infty$. For a monic polynomial $F=\prod_i(X-\alpha_i)$
and a prime $p$, put
$\Psi_p(F)=\prod_i(X-\alpha_i^p)$. Congruences of rational polynomials below are coefficientwise
in the local ring $\Z_{(p)}$, and a bar denotes reduction modulo $p$. For $c\in\Z$ let
\[
            H_{p,c}(X)=\frac{X^p+(c-X)^p-c}{p}\in\Z[X].
\]

For monic polynomials in $\Z[X]$, the lifting step \eqref{eq:improve}
below is a special case of a theorem of Mazur and Petrenko
\cite[Theorem~1.1(i)]{MP} on characteristic polynomials.
Applied to the companion matrix of $F$, part~(ii) gives
$\Psi_p(\Psi_p(F))\equiv\Psi_p(F)\pmod{p^2}$.
For the underlying power sum congruences see Schur
\cite[p.~433, (4)]{Schur}, Smyth \cite[(5)]{Smyth} and Arnold
\cite[Theorem~4]{Arnold}. Dimitrov \cite[Lemmas~2.1 and~2.5(i)]{Dimitrov}
uses related congruences in the proof of the Schinzel--Zassenhaus conjecture.
Habegger and Schmidt \cite[Lemma~2.4]{HS} treat iterates of $X^p+c$,
and Mello \cite[Lemmas~3.4--3.5]{Mello} proves the lifting step for
more general maps, raising the modulus from $p^t$ to $p^{t+1}$ for every $t\ge1$.
For odd $p$, $H_{p,1}(X)$ is the polynomial $f_p(-X)$ of Boyd,
Martin and Thom \cite[Lemma~2.5]{BMT}, who relate its roots in $\F_p$
to consecutive $p$th powers modulo $p^2$.

\begin{lemma}\label{lem:obstruction}
Let $U\in\Q[X]$ be monic and irreducible of even degree with
$p$-integral coefficients and $U(c-X)=U(X)$ for some $c\in\Z$.
Suppose a root $u$ is a $p$th power in $\Q(u)$. Then
\begin{equation}\label{eq:lift}
                  U\equiv\Psi_p(U)\pmod {p^2}.
\end{equation}
If $\rho\in\overline{\F}_p$ is a root of $\bar U$ of multiplicity
not divisible by $p$, then $\bar H_{p,c}(\rho)=0$. Equivalently,
\begin{equation}\label{eq:div}
                  \bar U\mid \bar U'\,\bar H_{p,c}.
\end{equation}
\end{lemma}
\begin{proof}
By the fundamental theorem of symmetric polynomials, each
coefficient of $\Psi_p(F)$ is an integral polynomial in the
coefficients of $F$. Modulo $p$ this polynomial is the $p$th
power of the corresponding coefficient, as an identity in
indeterminates. Thus, for monic $p$-integral polynomials of the same
degree,
\begin{equation}\label{eq:improve}
 F\equiv G\pmod p\quad\Longrightarrow\quad
 \Psi_p(F)\equiv\Psi_p(G)\pmod{p^2}.
\end{equation}
Indeed, the $p$th powers agree modulo $p^2$, and the other terms
have a common coefficient factor $p$.

Write $u=v^p$ with $v\in\Q(u)$. Then $v$ is $p$-integral and generates
$\Q(u)$. Its monic minimal polynomial $V$ satisfies
$\Psi_p(V)=U\equiv V\pmod p$. Applying \eqref{eq:improve} gives
\eqref{eq:lift}.

Write $u_i$ for the conjugates of $u$. By reflection and
\eqref{eq:lift}, the following two polynomials agree modulo $p^2$.
\[
 \prod_i\bigl(X-(c-u_i)^p\bigr),\qquad
 \prod_i\bigl(X-c+u_i^p\bigr).
\]
The first is $\Psi_p(U)$ and the second is its reflection since
the degree is even. Corresponding linear factors differ by
$-pH_{p,c}(u_i)$. Subtracting the products, dividing by $p$ and
reducing at a prime above $p$ in a splitting field leaves only the
terms in which one factor was changed. After division by the common reduced
product we obtain the rational function identity
\[
 \sum_{\rho}\frac{m_\rho\,\bar H_{p,c}(\rho)}
 {X-c+\rho^p}=0,
\]
where the sum is over the distinct residue roots and $m_\rho$ is the multiplicity of
$\rho$. The denominators are distinct, which proves the assertion
by partial fractions. Finally $\bar U'/\bar U$ has a simple pole
precisely at each root whose multiplicity is prime to $p$.
\end{proof}

\begin{proposition}\label{prop:odd}
Suppose $n\ge3$, $n\ne5$, and let $y$ be a zero of either $Q_n$
or $U_n$. If $y\in\Q(y)^p$ for an odd prime $p$, then
\begin{equation}\label{eq:range}
                       p>n/2,\qquad p\nmid n .
\end{equation}
\end{proposition}
\begin{proof}
Denote the polynomial in question by $P$ and its reflection
parameter by $c$, so $c=1$ for $Q_n$ and $c=c_n$ for $U_n$.
The polynomial $\bar H_{p,c}$ has degree $p-1$ if $p\nmid c$.
In the only other case $p=c=3$ it is the constant $-1$.
Thus Lemma~\ref{lem:obstruction} gives
\begin{equation}\label{eq:count}
 \#\{\rho\in\overline{\F}_p:\bar P(\rho)=0,\ p\nmid\ord_\rho\bar P\}
 \le p-1 .
\end{equation}

\smallskip\noindent
\textit{Primes dividing the index.}
For each $j\ge1$,
\begin{equation}\label{eq:modsum}
 E_j(X)\equiv\sum_{b=0}^{p-1}(-1)^b(X+b)^j\pmod p.
\end{equation}
Indeed the right side satisfies the shift identity and the
operator $f(X)\mapsto f(X+1)+f(X)$ is invertible on polynomials
of bounded degree, with diagonal entries two. The Euler coefficients
are integral at odd primes. In particular
$C_{pj}\equiv C_j^p$ and $E_{pj}\equiv E_j^p$ modulo $p$.

Suppose $n=p^a m$ with $a\ge1$ and $p\nmid m$. Write $y=A-Bx$
for a root $x$ of $Q_n$. We take $(A,B)=(0,-1)$ for $P=Q_n$,
and $(A,B)=(3,2)$ or $(2,1)$ for $P=U_n$ in odd or even degree,
respectively. Set
\[
 T_j(X)=(-B)^j E_j((A-X)/B),\qquad
 T_n=JP,\qquad
 J=\begin{cases}
 X-c/2,& n\text{ odd},\\
 (X-1)(X-(c-1)),& n\text{ even}.
 \end{cases}
\]
We have $T_n\equiv T_m^{p^a}\pmod p$. The roots of $J$ are distinct
modulo $p$, and each has multiplicity $-1\bmod p$ in $\bar P$.
For each such root $\gamma$, Lemma~\ref{lem:obstruction} gives
$H_{p,c}(\gamma)\equiv0\bmod p$.
In odd degree $\gamma=c-\gamma$. In even degree the two roots
are $1,c-1$. In both cases we obtain $\gamma^p\equiv\gamma\bmod p^2$,
so $\Psi_p(J)\equiv J\bmod p^2$.

By multiplicativity of $\Psi_p$ and
\eqref{eq:lift}--\eqref{eq:improve},
\[
 T_n\equiv\Psi_p(T_n)\equiv\Psi_p(T_m)^{p^a}
       \equiv T_m^{p^a}\pmod {p^2}.
\]
The last step uses $\Psi_p(T_m)\equiv T_m\bmod p$ and $a\ge1$.
Undo the affine change and pass to $C_n$. With $q=p^{a-1}$ this gives
\begin{equation}\label{eq:absurd}
 C_n(Y)\equiv C_m(Y)^{p^a}
       \equiv C_m(Y^q)^p\pmod{p^2},
\end{equation}
where the second congruence is obtained by taking $p$th powers
of a congruence modulo $p$.

Now $C_j(Y)=\sum_{i=0}^j\binom ji C_i(0)Y^{j-i}$.
Compare the coefficients of $Y^{n-2q}$. On the left we get
\[
 \binom n{2q}C_{2q}(0)
 =\frac{pm}{2}\binom{n-1}{2q-1}C_{2q}(0)
 \equiv\frac{pm}2\pmod{p^2}.
\]
Indeed $C_{2q}(0)\equiv C_2(0)=-1\bmod p$, and
$\binom{n-1}{2q-1}\equiv-1\bmod p$ by expanding
$(1+X)^{n-1}\equiv(1+X^{p^a})^m/(1+X)$ through degree $2q-1$.
On the right the coefficient is $-p\binom m2$, since $C_m$ has
no term of degree $m-1$. We obtain $p\mid m^2$, a contradiction.

\smallskip\noindent
\textit{Primes at most half the index.}
Now $p\nmid n$. Suppose $2p\le n$. Set $G=\bar E_n$, let
$k=\ord_0 G$, and let $N$ count the distinct nonzero roots of $G$
whose multiplicities are prime to $p$. Consider
\[
                W=XG'-nG.
\]
It has degree $n-1$, because the coefficient of $X^{n-1}$ in $G$
is $-n/2$. Replacing $G$ by $G(X+1)=2X^n-G(X)$ changes $W$ to
$-W$. Away from zero, the roots of $G(X)$ and $G(X+1)$ are
disjoint. Reflection identifies the roots of the latter with the
negatives of the former, preserving multiplicities. At a nonzero
root of multiplicity $h$ of either polynomial, $W$ has order
at least $h-1$, and at least $h$ if $p\mid h$. At zero the order
is at least $k$. Therefore
\begin{equation}\label{eq:W}
       n-1\ge k+2(n-k-N),\qquad N\ge(n-k+1)/2 .
\end{equation}

We claim $n-k\ge2p+1$. It suffices to find $i\ge2p+1$ with
$\binom ni E_i(0)\not\equiv0\bmod p$.
If $n<p^2$, put $i=2p+1$. Writing $n=bp+r$, we have
$2\le b<p$ and $1\le r<p$, so $\binom ni\equiv\binom b2 r\ne0$
modulo $p$. Also $E_i(0)\equiv E_3(0)=1/4$ by \eqref{eq:modsum}.
If $n\ge p^2$, take the largest power $i$ of $p$ not exceeding
$n$. Then $i\ge p^2\ge2p+1$, the binomial coefficient reduces to
the leading base-$p$ digit of $n$, and $E_i(0)\equiv E_1(0)=-1/2$.
This proves the claim.

It follows from \eqref{eq:W} that $N\ge p+1$.
Removing the forced factors of $E_n$ can affect at most one nonzero
root, and the affine change to $P$ is invertible modulo $p$.
This contradicts \eqref{eq:count}.
\end{proof}

\section{Irreducibility after power substitution}\label{sec:B}

We now prove the rational part of Theorem~\ref{thm:B}.
Fix $n\ge3$, $n\ne5$. Write $x$ for a root of $Q_n$ and $u$ for
the corresponding root of $U_n$. We have $K=\Q(x)=\Q(u)$.
The next estimate applies to both root systems. It uses the many
real embeddings at which two reflected roots have opposite signs.

\begin{proposition}\label{prop:large}
If $n\ge120$ and $p$ is an odd prime, neither $x$ nor $u$ belongs
to $K^p$.
\end{proposition}
\begin{proof}
Suppose $y=v^p$ in $K$, with $y=x$ or $u$. As in
Proposition~\ref{prop:odd}, take $c=1$ or $c_n$, respectively.
Then $p>n/2$. The involution $\tau$ given by $x\mapsto1-x$
is an automorphism of $K$ by irreducibility, and $\tau(y)=c-y$.
Put $w=\tau(v)$. Since $v^p+w^p=c$, we have $v+w\ne0$.

The number $2y$ is integral by Lemma~\ref{lem:integral}.
Hence $v,w$ are integral at odd primes, and their valuations under
any embedding into $\overline{\Q}_2$ are at least $-1/p$, with
$v_2(2)=1$. It follows that
\[
 v_2\bigl(\Nm_{K/\Q}(v+w)\bigr)\ge-d/p>-2 .
\]
This valuation is even, since $v+w$ lies in the fixed field of
$\tau$ and its norm from $K$ is a rational square. In particular
\begin{equation}\label{eq:normlower}
                        |\Nm_{K/\Q}(v+w)|\ge1 .
\end{equation}

We estimate the same norm at the infinite places.
Put $L=\lfloor n/10\rfloor$ and take $x_0=1/2$ for even $n$,
$x_0=1$ for odd $n$. By Lemma~\ref{lem:coeff},
\[
 |E_n(x_0)|\ge n!12^{-n/2}
 \ge\left(\frac{n}{e\sqrt{12}}\right)^n>2L^n .
\]
Here $e\sqrt{12}<9.5$ and $(10/9.5)^{120}>2$.
Iterating \eqref{eq:id}, for $1\le k\le L$ we obtain
\[
 |E_n(x_0+k)-(-1)^kE_n(x_0)|\le2k^n,
\]
since the difference is twice an alternating sum of increasing
nonnegative terms, the last at most $k^n$. The signs therefore
alternate. Choose a zero $x_j$ in $(x_0+j+1,x_0+j+2)$ for
$1\le j\le L-2$, and pair it with $1-x_j$.

The corresponding pairs of conjugates of $y$ have the form
$-t_j,c+t_j$. For $y=x$ we have $t_j=x_j-1$. For $y=u$ we have
$t_j=x_j-2$ in even degree and $t_j=2x_j-3$ in odd degree.
In all cases
\[
 \frac{c}{t_j}\le\frac{3}{j-1/2},\qquad t_j\le n,
\]
the latter because \eqref{eq:radius} bounds every conjugate of $y$
in modulus by $2+2\sqrt{n(n-1)/8}\le n$.
At either real embedding of the pair, the image of $v+w$ has
absolute value
\[
 (c+t_j)^{1/p}-t_j^{1/p}
 \le\frac{c\,t_j^{1/p}}{p\,t_j}
 < 2n^{1/p}\frac{3}{n(j-1/2)} .
\]
At each other embedding the bound $2n^{1/p}$ suffices.
Since $d/2\le5L+4$ and $d/(2p)<1$, we obtain
\begin{align*}
 |\Nm_{K/\Q}(v+w)|^{1/2}
 &\le 2^{d/2} n^{d/(2p)}
       \prod_{j=1}^{L-2}\frac{3}{n(j-1/2)}\\
 &\le 2^{5L+4}(10L+9)
       \prod_{j=1}^{L-2}\frac{3}{5L(2j-1)}
       =:T_L.
\end{align*}
But $T_{12}<9/25$, and for $L\ge12$,
\[
 \frac{T_{L+1}}{T_L}
 \le 32\frac{10L+19}{10L+9}\frac{3}{5(L+1)(2L-3)}<1 .
\]
This contradicts \eqref{eq:normlower}.
\end{proof}

\subsection*{A large divisor in the remaining range}
The roots $u$ are units, whereas the norm of $x$ usually has a
large prime divisor. In the range left by Proposition~\ref{prop:large},
a prime greater than twice the index will suffice.

\begin{lemma}\label{lem:primitive}
For every even $8\le m\le120$ other than $12$, some prime
$q\ge2m+1$ divides $2^m-1$.
\end{lemma}
\begin{proof}
Write $\ord_q(2)$ for the multiplicative order of $2$ modulo $q$.
By the Bang--Zsigmondy theorem \cite{Bang,Zsigmondy}, for every integer
$h>1$ other than $6$ there is a prime $q_h$ for which
$\ord_{q_h}(2)=h$. Suppose that all prime divisors of $2^m-1$
are less than $2m+1$. Since $q_m\equiv1\bmod m$, necessarily
$q_m=m+1$. We cannot have $8\mid m$, since then $2$ would be
a quadratic residue modulo $q_m$.

If $m\equiv2\pmod4$, then $m/2$ is odd. The prime $q_{m/2}$
is also $1\bmod m$, since $q_{m/2}-1$ is even. It cannot equal
$q_m$, a contradiction. Thus $m\equiv4\pmod8$.
Now $m/4$ is odd and greater than one, and $m/2\ne6$.
The three distinct primes $q_{m/4},q_{m/2},q_m$ are all $1\bmod m/2$.
They must therefore be the three numbers
\[
                    m/2+1,\qquad m+1,\qquad 3m/2+1 .
\]
The first two exceed three, so reducing modulo three gives $3\mid m$.
Thus $m\equiv12\pmod{24}$. For the four possibilities
$m=36,60,84,108$, the list contains, respectively,
$55,91,85,55$, all composite.
\end{proof}

\begin{proposition}\label{prop:small}
For $3\le n<120$, $n\ne5$, $x\notin K^p$ for every odd prime $p$.
\end{proposition}
\begin{proof}
For $n=4$ take $x=(1+\sqrt5)/2$. If $x=v^p$ with $p$ an odd
prime, then $v$ is an algebraic integer of norm $-1$ with
$1<v<x$. Its trace $v-1/v$ lies strictly between zero and one,
which is impossible.

Suppose $x=v^p$ in the other cases. Let $m$ be the even member
of $\{n,n+1\}$. By Proposition~\ref{prop:odd}, $p\ge m/2$.
Write $A=|\Nm_{K/\Q}(x)|$. From \eqref{eq:Q} and \eqref{eq:D},
\begin{equation}\label{eq:genocchi}
 A=|Q_n(0)|=\begin{cases}D_m,&n=m,\\2D_m/m,&n=m-1,\end{cases}
 \qquad D_m=2(2^m-1)|B_m| .
\end{equation}
Here $B_j$ denotes the Bernoulli number defined by
$t/(e^t-1)=\sum B_jt^j/j!$. The last identity follows from
$2/(e^t+1)=2/(e^t-1)-4/(e^{2t}-1)$.
For $n=3,6,11,12$ the respective values of $A$ are
$1/2,3,691/2,2073=3\cdot691$. None is a rational $p$th power.

For all remaining indices Lemma~\ref{lem:primitive} gives a prime
$q\ge2m+1$ dividing $2^m-1$. The Bernoulli recurrence
$\sum_{i=0}^j\binom{j+1}{i}B_i=0$ for $j\ge1$ shows by induction
that $B_m$ is integral at $q$, since $q>m+1$. Thus $v_q(A)>0$.

On the other hand, the denominator of $A$ divides $m$ by
Lemma~\ref{lem:integral}. Since $2^p\ge2^{m/2}>m$, a rational
$p$th power with this denominator must be integral. Hence
$A\ge q^p>(2m)^{m/2}$.
For the opposite inequality use $D_m=m!b_{m-1}<5m!/\pi^m$
and $m!\le e\sqrt m(m/e)^m$, the latter by the trapezoidal
inequality for $\log t$ on $[1,m]$. We find
\[
 \frac{A}{(2m)^{m/2}}
 <5e\sqrt m\left(\frac{m}{2e^2\pi^2}\right)^{m/2}
 <160\left(\frac{m}{144}\right)^{m/2}<1.
\]
The last expression is log-convex in $m$ and less than one at both
endpoints of $[6,120]$. This contradiction proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B} over $\Q$]
If $n\ne5,6$, Corollary~\ref{cor:zeros} gives real embeddings
under which $x$ has opposite signs. Neither $x$ nor $-x$ can
be a square in $K$. For $n=6$ the norm of each is three.
Propositions~\ref{prop:large} and~\ref{prop:small} exclude all odd
prime powers of either sign, since $-1$ is an odd power.
Apply \eqref{eq:capelli}. Finally $Q_5(\eps X^r)=Q_4(\eps X^r)^2$.
\end{proof}

\section{The translated roots}\label{sec:units}

The values $u=3-2x$ and $u=2-x$ that entered the proof of
Theorem~\ref{thm:A} are algebraic units. We consider power
substitutions in their polynomials and then determine all
multiplicative relations among their conjugates.

\begin{theorem}\label{thm:translated}
Let $n\ge3$, $r\ge1$, and $\eps\in\{1,-1\}$. The polynomial
$U_n(\eps X^r)$ is irreducible over $\Q$ except when $n=5$
or when $n=4$, $\eps=1$ and $r$ is even.
\end{theorem}
\begin{proof}
We have $U_5(X)=(X^2-4X-1)^2$ and
\[
 U_4(X)=X^2-3X+1,\qquad
 U_4(X^2)=(X^2-X-1)(X^2+X-1).
\]
In degree four we may take $u=\phi^2$ with $\phi=(1+\sqrt5)/2$.
By the rational case of Theorem~\ref{thm:B} applied to $Q_4$, $\phi$ is no odd prime
power in $\Q(\sqrt5)$, so neither is $\phi^2$ by B\'ezout's identity.
Also $-u$ is negative, and $u/4$ cannot be a fourth power since
$\pm\phi/2$ has norm $-1/4$. This proves the claims for $n=4,5$
by \eqref{eq:capelli}. Henceforth $n\notin\{4,5\}$ and $K=\Q(u)$.

\smallskip\noindent
\textit{Squares.}
For even $n$, the integral polynomial $E_n$ has only odd powers
below the leading term, giving
$X\bar E_n'=\bar E_n+X^n$ in characteristic two. Thus a multiple
root could only be zero. Reflection would then make one a multiple
root as well, which is impossible. In particular $Q_n$ is squarefree modulo two, as is $U_n(\pm X)$. The latter
has reflection parameter $\pm3$.
Both $H_{2,3}$ and $H_{2,-3}$ have degree two modulo two, whereas
$U_n$ has degree at least four. Lemma~\ref{lem:obstruction}
excludes either square.

For odd $n$, write
\[
 C_n(Y)=\sum_{2j\le n}\binom n{2j}\varepsilon_{2j}Y^{n-2j},
 \qquad
 \operatorname{sech}t=\sum_{j\ge0}\varepsilon_{2j}\frac{t^{2j}}{(2j)!}.
\]
All $\varepsilon_{2j}$ are odd by induction in
$\cosh t\operatorname{sech}t=1$, since the even-indexed binomial coefficients
in row $2j$ sum to $2^{2j-1}$ for $j>0$. Hence
$C_n(Y)\equiv Y(Y+1)^{n-1}\pmod2$, by expanding $(Y+1)^{n-1}$
in even powers. Thus $U_n(\pm X)\equiv(X-1)^d\pmod2$.
Since $\Psi_2((X-1)^d)=(X-1)^d$, if $\pm u$ were a square then \eqref{eq:lift} and \eqref{eq:improve}
would force $U_n(\pm X)\equiv(X-1)^d\pmod4$.
For $n\equiv3\pmod4$ this contradicts the coefficient
$\mp2d$ of $X^{d-1}$, since $d\equiv2\pmod4$.

For $n\equiv1\pmod4$, $n\ge9$, we have
$E_n(0)=-n![t^n]\tan(t/2)<-2$.
Indeed $E_9(0)=-31/2$, and the absolute values grow by the
coefficient bound in Lemma~\ref{lem:coeff}.
Since $E_n(3/2)=2^{1-n}>0$ and $E_n(2)=2+E_n(0)<0$,
there is a root $x>3/2$. Thus $3-2x$ is a negative conjugate of
$u$, and reflection gives a positive one. The corresponding
embeddings of $K$ are real, excluding squares of both signs.

\smallskip\noindent
\textit{Odd powers.}
If $u=v^p$ for an odd prime $p$, Propositions~\ref{prop:odd}
and~\ref{prop:large} give $n<120$, $p>n/2$ and $p\nmid n$.
As $v$ is integral, we have
\[
 \Tr_{K/\Q}(v)\equiv\Tr_{K/\Q}(u)=c_nd/2\pmod p
\]
by Frobenius and reflection. Every conjugate of $u$ has modulus
at most $2n$ by \eqref{eq:radius}. If $p>4n$, then
$|\Tr_{K/\Q}(v)|\le d(2n)^{1/p}<3d/2$, since $2n<(3/2)^{4n}$.
The two traces differ by a nonzero integer of modulus less than
$4n$, which is impossible. For the remaining $4\,773$ pairs
$(n,p)$, Appendix~\ref{app:finite} shows that \eqref{eq:div}
fails. The same exclusion holds for $-u$ since $p$ is odd. We conclude by \eqref{eq:capelli}.
\end{proof}

\subsection*{Relations within an orbit}
Let $u_1,\ldots,u_s$ be the distinct roots of $U_n$.
In odd degree other than five, the reciprocal of the root in the
open unit disk is, up to sign, a Pisot unit. The corresponding
assertion below is a case of Mignotte's theorem \cite{Mignotte}.
We include the short argument alongside the one for even degree.

\begin{theorem}\label{thm:relations}
For $n\ge3$, $n\notin\{5,6\}$, and integers $e_1,\ldots,e_s$,
\[
             \prod_{i=1}^s u_i^{e_i}=1
       \quad\Longleftrightarrow\quad e_1=\cdots=e_s .
\]
In degree five the two exponents must be equal and even.
In degree six, order the units in pairs with sum three. The
relations are exactly $(a,a,b,b)$ with $a\equiv b\pmod6$.
\end{theorem}

\begin{lemma}\label{lem:rank}
Let $u_1,\ldots,u_{2m}$ be a single Galois orbit of nonzero
numbers with product one. Suppose either that
$|u_i|>1$ for $i>1$, or that, for some $R\ge1$,
\[
     |u_i|\le R\quad(i>1),\qquad |u_1|R^{m-1}<1.
\]
Then a multiplicative relation has all exponents equal.
\end{lemma}
\begin{proof}
Assume that the exponents are not all equal. Subtract their
minimum and divide by their range to obtain a vector $v$ with
minimum zero and maximum one. For every Galois permutation of
$v$, the dot product with $(\log|u_i|)_i$ is zero. This follows
by taking absolute values and logarithms, using $\prod_i u_i=1$.

Choose permutations $v^+,v^-$ from this action such that
$v_1^+=1$ and $v_1^-=0$. In the first case the vector $1-v^+$
has zero first coordinate, is nonnegative and nonzero, and
has strictly positive dot product, a contradiction.
In the second case put $w=(1+v^+-v^-)/2$, with $1$ denoting
the all-ones vector. Then $0\le w_i\le1$, $w_1=1$ and
$\sum_i w_i=m$. Hence
\[
 1=\prod_i |u_i|^{w_i}\le |u_1|R^{m-1}<1 ,
\]
again a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:relations}]
Apart from degree five, Theorem~\ref{thm:A} gives transitivity,
and the product of the units is one. In odd degree the unit
disk count gives the first case of Lemma~\ref{lem:rank}.
For even $n\ge12$, Lemma~\ref{lem:product} gives the second.
For $n=4$, the two units $(3\pm\sqrt5)/2$ satisfy the first condition.

It remains to check the bounds for $n=8,10$.
In \eqref{eq:low}, we have
$t=u(u-3)$ and $(u-3/2)^2=9/4+t$.
For $n=8$, $L_8$ has a root in $(-1/5,0)$, yielding a unit
in $(0,7/100)$. Every root satisfies $|t|^3\le5|t|+1$,
so $|t|<5/2$ and $|u|<37/10$.
Now $(7/100)(37/10)^2<1$.

For $n=10$ the quartic $L_{10}$ is strictly convex on $\mathbb R$.
By substitution it has real roots $a\in(1/24,1/22)$ and
$b\in(1,2)$. The negative solution of $u(u-3)=a$ has modulus
less than $a/3<1/66$. The two remaining roots $t,\bar t$ satisfy
$\operatorname{Re}t=(2-a-b)/2<1/2$ and $|t|^2=1/(ab)<24$.
Consequently
\[
 \left|\frac94+t\right|^2
 <\frac{81}{16}+\frac94+24<\left(\frac52\right)^4.
\]
This gives $|u|<4$ for the nonreal pair of $t$-values, and the same
bound is clear for $a,b$. We have $4^3/66<1$, as required.

In degree five the two units are $2\pm\sqrt5$, of product $-1$
and unequal moduli. This gives the stated relations.
In degree six the two $t$-values are $\zeta,\zeta^2$ for a primitive
cube root of unity $\zeta$. Over $K=\Q(\zeta)$ the discriminants
$9+4\zeta$ and $9+4\zeta^2$ have independent square classes.
Indeed, each has norm $61$, and their product $61$ is not a square
in $K$ since $K\cap\mathbb R=\Q$.
Thus there are automorphisms interchanging the two members of
either pair while fixing the other pair. Within each pair the
moduli are unequal, since the sum is three and the product
has modulus one. Dividing a relation by its image under either
interchange forces the exponents in that pair to agree.
The pair products $-\zeta,-\zeta^2$ are inverse primitive sixth
roots of unity, giving the congruence in the statement.
\end{proof}

\section{Quadratic fields and products}\label{sec:fields}

\begin{theorem}\label{thm:k}
Let $k$ be an imaginary quadratic field, $n\ge3$ and $r\ge1$.
Suppose one of $Q_n(\pm X^r)$, $U_n(\pm X^r)$ is irreducible over $\Q$.
It remains irreducible over $k$ with precisely the following exceptions.
\begin{enumerate}
\item If $n=6$ and $k=\Q(\sqrt{-3})$, all four polynomials split
into two irreducible factors.
\item For $U_n(-X^r)$ with $r$ even, there are four more pairs
$(n,k)$, namely
\[
 (3,\Q(\sqrt{-2})),\quad(3,\Q(\sqrt{-6})),\quad
 (4,\Q(i)),\quad(4,\Q(\sqrt{-5})).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
A rational irreducible polynomial with a real root $v$ stays
irreducible over $k$, since $[k(v):\Q(v)]=2$ and hence
$[k(v):k]=[\Q(v):\Q]$. For $n\ne6$, Corollary~\ref{cor:zeros}
gives roots of $Q_n$ of both signs. A negative one gives a positive
root of $U_n$. Thus the real-root argument applies to all the
polynomials with $n\ne6$ except possibly $U_n(-X^r)$ with $r$ even.

\smallskip\noindent
\textit{Degree six.}
For $n=6$ put $L=\Q(\zeta)$ for a primitive cube root of unity
$\zeta$. We have
\[
 U_6(X)=\prod_{i=1}^2(X^2-3X-\zeta^i),\qquad
 Q_6(X)=\prod_{i=1}^2(X^2-X-2-\zeta^i).
\]
Choose $x$ with $x(x-1)=2+\zeta$, and put $u=2-x$. Then
$K=\Q(x)=\Q(u)=L(\sqrt{9+4\zeta})$. For $y=\pm x$ the binomial $X^r-y$ is irreducible over $K$
by Section~\ref{sec:B}. For $y=\pm u$ this follows from
Section~\ref{sec:units}.
Thus if $k=L$, the two displayed factors in each product stay
irreducible after the indicated substitutions, by the tower law
for $i=1$ and complex conjugation for $i=2$.

No quadratic field other than $L$ lies in $K$. Indeed, if
$\Q(\sqrt b)\ne L$ lay in $K$, with $b\in\Q^\times$ nonsquare,
then $K=L(\sqrt b)$ and $(9+4\zeta)/b$ would be a square in $L$.
Its norm $61/b^2$ is not a rational square.

Suppose $k=\Q(\sqrt b)\ne L$, $b\in\Q^\times$. Then $[Kk:K]=2$, so $[k(y):k]=4$.
If $y=z^p$ in $Kk$ for an odd prime $p$, taking the norm to $K$
gives $y^2=\mathrm N_{Kk/K}(z)^p$. Since $(2,p)=1$, this would
make $y$ a $p$th power in $K$, already excluded above.
If either $y$ or $-y$ were a square in $Kk$, it would be a
square or $b$ times a square in $K$, by expanding
$(s+t\sqrt b)^2$ with $s,t\in K$. Its norm to $L$ would therefore
be a square in $L$. But $\mathrm N_{K/L}(\pm x)=-(2+\zeta)$ has
absolute norm three, and $\mathrm N_{K/L}(\pm u)=-\zeta$ has
order six. The latter has square roots of order twelve, hence
degree four over $\Q$. This excludes both signs. The binomial
criterion over $Kk$ settles degree six. This completes the proof of
Theorem~\ref{thm:B}.

\smallskip\noindent
\textit{Negative substitutions in the translated polynomial.}
Now take $n\notin\{5,6\}$, $r$ even and $K=\Q(u)$ for a real root $u$
of $U_n$. The polynomial $U_n$ stays irreducible over $k$.
By the same norm argument, odd prime powers in $Kk$ are excluded.
If either sign of $u$ is a square in $Kk$, then
\begin{equation}\label{eq:twist}
                        u\in\Q^\times (K^\times)^2.
\end{equation}
This is impossible whenever $U_n$ has real roots of both signs.

We first exclude \eqref{eq:twist} for all $n\ge7$. It suffices
to find a negative root of $U_n$ or to check the square classes
locally. For odd $n\ge19$, $E_n(2)$ and $E_n(3)$ have opposite
signs. For even $n\ge20$ the same holds at $5/2$ and $7/2$.
Indeed, by \eqref{eq:Fourier},
\begin{align*}
 |E_n(0)|&>3n!/\pi^{n+1}>2\cdot2^n &&(n\text{ odd},\ n\ge19),\\
 |E_n(1/2)|&>3n!/\pi^{n+1}>2(5/2)^n &&(n\text{ even},\ n\ge20).
\end{align*}
The numerical inequalities follow at $19,20$ from $\pi<22/7$
and then by induction. The shift identity gives the signs, since
$|E_n(t+j)-(-1)^j E_n(t)|\le2(t+j-1)^n$ for $t\ge0$, $j\ge1$,
as in Proposition~\ref{prop:large}. Each interval yields a negative
root under \eqref{eq:U}. Section~\ref{sec:units} already treats
$n=9,13,17$. For $n=10$ use $L_{10}(1)<0$ in \eqref{eq:low}.
For $n=14,18$ we have $E_n(1/2)<-2(3/2)^n$ by the same estimate
starting at $14$. Thus $E_n(5/2)<0$ and a larger real root exists.

For the remaining six indices let $D=X^2+aX+b$. The following
congruences in $\F_q[X]$ are obtained by \eqref{eq:modsum} and
monic division using \eqref{eq:U}.
\[
\begin{array}{c|rrrrrr}
 n&7&8&11&12&15&16\\ \hline
 q&3&7&7&7&7&7\\
 a&2&4&3&4&3&1\\
 b&2&6&6&3&5&3\\
 h&1&1&6&4&1&4
\end{array}
\qquad\qquad U_n\equiv hD\pmod{D^2}.
\]
In each case $h\ne0$ and $b$ is a nonsquare modulo $q$.
Since $D$ and $\bar U_n/D$ are coprime, Hensel's lemma lifts $D$
to a monic quadratic factor over $\Q_q$. The product of its roots
is a nonsquare. Yet if $u=Bf(u)^2$, $B\in\Q^\times$, $f\in\Q[X]$,
then for the two lifted roots $\alpha,\beta$ we have
$\alpha\beta=(Bf(\alpha)f(\beta))^2$, a square in $\Q_q$
by symmetry. This proves the exclusion.

Finally, for $n=3$ take $u=2+\sqrt3=2((1+\sqrt3)/2)^2$.
Thus $-u$ is a square in $Kk$ exactly when $\sqrt{-2}\in Kk$.
The three quadratic subfields of this biquadratic field give
the two possibilities in part~(2). For $n=4$, $u=\phi^2$ as
above, so the analogous condition is $i\in Kk$, again giving
the stated two possibilities. The obstruction $u\in4(Kk)^4$
would force $\sqrt u/2$ or $-\sqrt u/2$ to be a square in $Kk$.
In degree three even $\sqrt u$ is absent, since $Kk\cap\R=K$
and $\sqrt2\notin K$. In degree four each of $\pm\phi/2$ has negative
norm from $K$ and hence cannot be a rational multiple of a square
in $K$. This completes the proof by \eqref{eq:capelli}.
\end{proof}

\subsection*{Products with varying exponents}
Theorem~\ref{thm:B} extends the product criterion in \cite{Zeros}
to signed power substitutions. For $n,r\ge1$ and $\eps=\pm1$ write
$E_{n,r}^{\eps}=E_n(\eps X^r)$, where the superscript denotes the sign.
Let
\[
 I_+(r)=\{\ell:\ell\mid r\},\qquad
 I_-(r)=\{\ell:\ell\mid 2r,\ \ell\nmid r\}
\]
be the indices of the cyclotomic factors of $X^r-1$ and $X^r+1$.

\begin{theorem}\label{thm:products}
For a finitely supported integer array $(z_{n,r}^{\eps})$,
the product $\prod_{n,r,\eps}(E_{n,r}^{\eps})^{z_{n,r}^{\eps}}$
is a polynomial if and only if, for each sign and all $r,\ell\ge1$,
\begin{align*}
 z_{n,r}^{\eps}&\ge0 \quad(n\ge3,\ n\notin\{4,5\}),&
 z_{4,r}^{\eps}+2z_{5,r}^{\eps}&\ge0,\\
 \sum_{n\ {\rm odd}}z_{n,r}^{\eps}&\ge0,&
 \sum_{\substack{\delta=\pm1,\ s\ge1\\ \ell\in I_\delta(s)}}
 \ \sum_{n\ {\rm even}}z_{n,s}^{\delta}&\ge0 .
\end{align*}
Every identity between finite products follows from
\begin{equation}\label{eq:relations}
 (E_{4,r}^{\eps})^2E_{1,r}^{\eps}=E_{5,r}^{\eps}(E_{2,r}^{\eps})^2,
 \qquad E_{2,2r}^{+}=E_{2,r}^{+}E_{2,r}^{-}.
\end{equation}
For positive substitutions alone the first identity with $\eps=1$
suffices.
\end{theorem}
\begin{proof}
For $n\ge3$, $n\ne5$, the irreducibles $Q_n(\eps X^r)$ are pairwise
distinct. Indeed, $Q_n(1-X)=Q_n(X)$ makes the subleading
coefficient of $Q_n$ equal to $-d_n/2$. The gap between the
two highest exponents recovers $r$ and the sign of the second
coefficient recovers $\eps$. Corollary~\ref{cor:zeros} recovers $n$.
Each polynomial has at least three terms and is noncyclotomic,
since $Q_n$ has a root greater than one or, for $n=6$, constant term
three. The binomials $X^r-\eps/2$ are distinct irreducibles by
Eisenstein on taking reciprocals, and have no root of unity.

Thus the four inequalities record the orders at $Q_n(\eps X^r)$
for $n\ne4,5$, at $Q_4(\eps X^r)$, at $X^r-\eps/2$ and at
$\Phi_\ell(X)$, respectively. The order at zero is the sum of
the cyclotomic orders weighted by $\varphi(\ell)$, since
$\sum_{\ell\in I_\delta(s)}\varphi(\ell)=s$ for either sign.

For an identity, all orders vanish. Cancel common terms.
At each $(r,\eps)$ only indices $1,2,4,5$ can remain, and
$z_{4,r}^{\eps}=-2z_{5,r}^{\eps}$, $z_{1,r}^{\eps}=-z_{5,r}^{\eps}$.
The first identity in \eqref{eq:relations} therefore leaves only
factors of index two after cancellation. For positive substitutions
alone, descending on $\ell$ in the last equality gives
$z_{2,\ell}^+=0$ for the remaining exponents. With both signs allowed,
expand $E_{2,2r}^+$ by the second identity until all positive
substitutions have odd exponent. The factors left are multiplicatively
independent. Indeed, for a negative substitution of largest exponent
$s$, $\Phi_{2s}$ occurs only in that factor. Once these factors
cancel, the positive case applies.
\end{proof}

\section{Alternating power sums}\label{sec:alternating}

For $n\ge2$, let $\eta=n\bmod 2$ and define $A_n,B_n^*$ by
\begin{align}
 \sum_{j=0}^{2N}(-1)^j j^n
 &=N^{1+\eta}(2N+1)^{1-\eta} A_n(N),\label{eq:evenS}\\
 \sum_{j=0}^{2N+1}(-1)^j j^n
 &=-(N+1)^{1+\eta}(2N+1)^{1-\eta} B_n^*(N).\label{eq:oddS}
\end{align}
The star distinguishes the second constituent from a Bernoulli
number. We have $A_2=B_2^*=1$. For $n\ge3$, \eqref{eq:sum} gives
\begin{equation}\label{eq:constituents}
 (A_n(N),B_n^*(N))=
 \begin{cases}
 (Q_n(2N+1),Q_n(2N+2)),& n\text{ even},\\
 (-2F_n(-2N),2F_n(2N+2)),& n\text{ odd}.
 \end{cases}
\end{equation}
Theorem~\ref{thm:A} settles the even case of Lucian's question
\cite{Lucian}. To prove Theorem~\ref{thm:C} we return to the idea
of evaluating a factor close to a zero. This time two zeros
lie close to $2$, and a factorization could separate them.
A second pair close to $-2$ will preclude that possibility.

\subsection*{A constraint at two points}
Throughout the proof of Theorem~\ref{thm:C} let $n\ge3$ be odd.
Since $E_n'(0)=0$ and $E_n''(0)=n(n-1)E_{n-2}(0)\ne0$,
$F_n$ is monic of degree $n-2$ with nonzero constant term.
Two applications of \eqref{eq:id} give
\begin{equation}\label{eq:vals}
        F_n(2)=1/2,\qquad F_n(-2)=(1-2^n)/2 .
\end{equation}

\begin{lemma}\label{lem:factor}
For every monic rational factor $G$ of $F_n$ we have
\[
        |G(2)|\le 2^{\deg G/2},\qquad
        G(-2)/G(2)\in\Z\setminus\{0\}.
\]
\end{lemma}
\begin{proof}
Apart from the leading coefficient, the only nonzero coefficients
are indexed by even $k$, $2\le k<n$, and satisfy
\begin{equation}\label{eq:val}
 v_2([X^{k-2}]F_n)=v_2\left(\binom n{k-1}/k\right)
 \ge-v_2(k)\ge-k/2 .
\end{equation}
Indeed $(n-k+1)E_{n-k}(0)$ is odd by Lemma~\ref{lem:integral},
and $\binom nk/(n-k+1)=\binom n{k-1}/k$.
The valuation for $k=2$ is exactly $-1$. Thus every zero $z$ in
$\overline{\Q}_2$ satisfies $v_2(z)\le1/2$, since otherwise
the constant term would strictly dominate. Consequently
\[
 v_2(G(\pm2))=\sum_{G(z)=0}v_2(z)\le\deg G/2 .
\]
Both $G$ and $F_n/G$ have coefficients in $\Z[1/2]$ by Gauss's lemma.
Equation~\eqref{eq:vals} makes $G(2)$ a signed power of two.
The quotient $G(-2)/G(2)$ is dyadic of valuation zero, hence an
odd integer.
\end{proof}

In particular every nonconstant factor has a zero in
$|z-2|\le\sqrt2$. Also \eqref{eq:val} shows $2F_n(2X)\in\Z[X]$,
so both constituents in \eqref{eq:constituents} are integral.

\subsection*{Two pairs of zeros}
Assume $n\ge55$. Put
\[
 D=\frac{4n!}{\pi^{n+1}},\qquad \sigma=(-1)^{(n+1)/2},\qquad
 W(z)=E_n(z)-E_n(0).
\]
We will use
\begin{equation}\label{eq:facsize}
                      \sqrt D>2^n n^4/5 .
\end{equation}
At $n=55$ this follows from $100\cdot55!(7/22)^{56}>4^{55}55^8$.
Thereafter $\sqrt{(n+1)/\pi}>2(1+1/n)^4$.

\begin{lemma}\label{lem:pairs}
There are exactly two zeros of $F_n$ in $|z-2|\le3/2$, and both
satisfy $|z-2|<D^{-1/2}$. There are exactly two zeros in
$|z+2|<2^{n/2}D^{-1/2}$. The first pair is nonreal if
$n\equiv1\pmod4$, and the second is nonreal if $n\equiv3\pmod4$.
All counts include multiplicity.
\end{lemma}
\begin{proof}
The Appell expansion and \eqref{eq:Fourier} give the polynomial identity
\[
 \frac{W(z)}D=\frac{z^n}D+
 \sigma\sum_{\substack{2\le j<n\\j\ {\rm even}}}
 (-1)^{j/2}\lambda(n+1-j)\frac{(\pi z)^j}{j!}.
\]
For $s\ge2$ integral comparison gives
$\lambda(s)-1\le3^{-s}(1+3/(2(s-1)))\le(5/2)3^{-s}$.
Bounding the cosine tail from index $n$ by $3^{-n}e^{3\pi|z|}$
and using $|z|^n/D=(\pi/4)(\pi|z|)^n/n!$, we obtain
\begin{equation}\label{eq:cos}
 \left|W(z)/D-\sigma(\cos(\pi z)-1)\right|
 \le 3^{1-n}e^{3\pi|z|}<1/100\qquad(|z|\le7/2).
\end{equation}
On $|z-2|=3/2$ we have
$|1-\cos(\pi z)|=2|\sin(\pi z/2)|^2\ge2\dist(z,2\Z)^2\ge1/2$.
The middle inequality follows from $\sin(\pi t/2)\ge t$ for
$0\le t\le1$ and $\sinh t\ge t$ for $t\ge0$. Rouch\'e's theorem
gives exactly two zeros inside.

The difference in \eqref{eq:cos} vanishes to order at least two
at zero. After division by $z^2$ it is still bounded by $1/100$
on the unit disk, by the maximum modulus principle. For $|z|\le1/3$
the terms beyond the quadratic in the cosine series, divided by
$z^2$, have total modulus at most
$\pi^4/(9\cdot4!)\,(1-1/27)^{-1}<1/2$. Consequently
\[
             |W(z)|>4D|z|^2\qquad(z\in\C,\ 0<|z|\le1/3).
\]
For real $z$ in this range the sign of $W(z)$ is $-\sigma$.
By \eqref{eq:id},
\begin{align*}
 W(2+z)&=W(z)+2((1+z)^n-z^n),\\
 W(-2+z)&=W(z)+2((z-2)^n-(z-1)^n).
\end{align*}
Write $r=D^{-1/2}$ and $s=2^{n/2}r$. From \eqref{eq:facsize},
$ns<1/1000$. On $|z|\le s$ the two added terms have moduli
less than $3$ and $3\cdot2^n$, respectively, since
$(1+s)^n\le e^{ns}<1.01$. Thus $W(z)$ dominates on the circles
of radii $r$ and $s$, respectively. Rouch\'e's theorem gives the
two stated pairs. On the real interval $|z|\le s$ the added terms
are respectively positive and negative, proving the assertions
about nonreal zeros.
\end{proof}

\subsection*{A product of distances}
To compare the two evaluations we must also control the contribution
of the other zeros. For a monic polynomial $f$ set
\[
 \mathcal M(f)=\prod_{f(z)=0}\max\{|z-2|,|z+2|\}.
\]
The product is multiplicative. The criteria of
Bonciocat, Bonciocat, Bugeaud and Cipu \cite{BBC} use a uniform
bound for a ratio of distances. Here it suffices to bound the
whole product.

\begin{lemma}\label{lem:jensen}
For odd $n\ge55$, we have $\mathcal M(F_n)<2Dn^4$.
\end{lemma}
\begin{proof}
For a real monic $f$ of degree $h$, the polynomial
\[
 (T-1)^hf\left(2\frac{T+1}{T-1}\right)
 =\prod_{f(z)=0}\bigl((2-z)T+(2+z)\bigr)
\]
has Mahler measure $\mathcal M(f)$. Taking the logarithmic mean
on the unit circle and putting $y=-2\cot(\theta/2)$ gives
\[
 \log\mathcal M(f)=\int_0^\infty \log|f(iy)|\,d\mu(y),
 \qquad d\mu(y)=\frac{4\,dy}{\pi(4+y^2)}.
\]
Indeed the mean of $\log|a e^{i\theta}+b|$ is
$\log\max(|a|,|b|)$ by Jensen's formula, and the factor
$(T-1)^h$ contributes zero. The measure has mass one and
$\int\log y\,d\mu(y)=\log2$ by the substitution $y\mapsto4/y$.

The expansion in Lemma~\ref{lem:pairs} gives
$|F_n(iy)|\le 2Dy^{-2}\sum_{j=0}^n(\pi y)^j/j!$ for $y>0$.
With $b=n/\pi$ the sum is at most $e^{\pi y}$ for $y\le b$ and
$e^n(y/b)^n$ for $y>b$. Its logarithm therefore has integral at most
\[
 \int_0^b\frac{4y\,dy}{4+y^2}
 +\frac{4n}{\pi}\int_b^\infty\frac{1+\log(y/b)}{y^2}\,dy
 =2\log(1+b^2/4)+8 .
\]
Exponentiating gives
$\mathcal M(F_n)\le(D/2)e^8(1+n^2/(4\pi^2))^2<2Dn^4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Suppose $n\ge55$ and $F_n$ is reducible. Lemmas~\ref{lem:factor}
and~\ref{lem:pairs} show that it has exactly two irreducible factors
over $\Q$, counted with multiplicity. Each must take one zero
near $2$. Thus $n\equiv3\pmod4$, since otherwise complex conjugation
would keep these two zeros together.

Write $F_n=GH$, both factors monic, with $G$ containing the
nonreal pair near $-2$. In $\mathcal M(G)$ use the distances to
$-2$ except at this pair, where the distances to $2$ exceed three.
In $\mathcal M(H)$ use the distances to $2$ except at the one
zero near $2$. We obtain
\[
 \mathcal M(G)\ge |G(-2)|\,\frac{9D}{2^n},\qquad
 \mathcal M(H)\ge |H(2)|\,3\sqrt D .
\]
But $|G(-2)|\ge |G(2)|$ and $|F_n(2)|=1/2$. Hence
\[
 \mathcal M(F_n)\ge\frac{27D^{3/2}}{2^{n+1}}>2Dn^4
\]
by \eqref{eq:facsize}, contradicting Lemma~\ref{lem:jensen}.
The odd indices $3\le n\le53$ are verified in Appendix~\ref{app:finite}.

It remains to pass from $F_n$ to its power substitutions.
Let $n\ge5$ be odd and $h=n-2$. For $1\le j\le h$,
the coefficient of degree $h-j$ of $F_n$ is $\binom nj E_j(0)$.
It vanishes for even $j$ and has valuation at least
$-v_2(j+1)$ for odd $j$ by Lemma~\ref{lem:integral}. Hence
\begin{equation}\label{eq:dyadic}
 2^h F_n(Y/2)\equiv Y^h-nY^{h-1}
                  +2\binom n3Y^{h-3}\pmod4 .
\end{equation}
The simple root $1$ modulo two lifts to a unit $\gamma\in\Z_2$.
For any root $z$ of $F_n$, irreducibility therefore gives an embedding
$\Q(z)\hookrightarrow\Q_2$ taking $z$ to $\gamma/2$.
For $n=3$ take $z=3/2$ directly. In either case, if
$a,b\in\Q$ satisfy $v_2(a)\ge0$ and $v_2(b)=0$, then $(z-a)/b$
has valuation $-1$ at this embedding. Hence $X^r-(z-a)/b$
is irreducible over $\Q(z)$ by Eisenstein applied to its monic
reciprocal over $\Q_2$. The tower argument of
Section~\ref{sec:local} proves the stronger assertion that
$F_n(a+bX^r)$ is irreducible for all such $a,b$.
\end{proof}

\subsection*{Power substitutions in the two constituents}
In fact the irreducibility in Lucian's question survives both
signs and all power substitutions once $n\ge4$.

\begin{theorem}\label{thm:AB}
For $n\ge4$, $r\ge1$ and $\eps\in\{1,-1\}$ both
$A_n(\eps X^r)$ and $B_n^*(\eps X^r)$ are irreducible over $\Q$.
For $n=3$ the same holds for $A_3(\eps X^r)$, while
$B_3^*(X^r)$ is irreducible precisely when $4\nmid r$ and
$B_3^*(-X^r)$ precisely when $r$ is odd.
\end{theorem}
\begin{proof}
First let $n\ge4$ be even. We claim that $Q_n(a+bX^r)$ is
irreducible for all $a,b\in\Q$ with $v_2(a)\ge0$ and $v_2(b)=1$.
The reduction of $E_n$ modulo two is squarefree by the derivative
argument in Section~\ref{sec:units}, valid also for $n=4$.
Thus $\bar Q_n$ is squarefree with no root in $\F_2$.
For a root $x$ of $Q_n$, the extension $\Q_2(x)/\Q_2$ is
unramified by Hensel's lemma, and $x-a$ is a unit.
The reciprocal of $X^r-(x-a)/b$ is Eisenstein after scaling to be
monic. The tower argument preceding \eqref{eq:capelli} proves
the claim, which gives the even case by \eqref{eq:constituents}.

Now let $n\ge5$ be odd and $h=n-2$. We prove irreducibility of
$F_n(2a+2\eps X^r)$ for all integers $a\ge0$. For any root $z$ of $F_n$ use
the embedding taking $z$ to $\gamma/2$ from \eqref{eq:dyadic}.
At this embedding $y=(z-2a)/2$ has valuation $-2$, excluding
all odd prime powers.

If $n\equiv1\pmod4$, then $\binom n3$ is even and
$\gamma\equiv1\pmod4$. Thus $-y$ cannot be a square since
$-4y\equiv3\pmod4$. Also $F_n(0)=\binom n2 E_{n-2}(0)>0$
by \eqref{eq:Fourier}. The monic polynomial $F_n$ has odd degree,
so it has a negative real root, giving an embedding at which $y<0$.

If $n\equiv3\pmod4$, then $\binom n3$ is odd. The points
$(h-3,-2)$ and $(h-1,-1)$ form a lower edge of the dyadic Newton
polygon of $F_n$. Indeed, the leading point $(h,0)$ lies above the
line and $v_2(j+1)<(j+1)/2$ for every odd $j\ge5$.
The edge has slope $1/2$ and length two, so exactly two roots
have valuation $-1/2$. Each has local degree at most two since
its local conjugates have the same valuation, and ramification
index divisible by two. Thus it generates a ramified quadratic
extension. At this place $y$ has valuation $-3$ when the valuation
of a uniformizer is one. This excludes squares of either sign.
The criterion \eqref{eq:capelli} proves the claim for odd $n\ge5$.
Take $a=0,1$ in \eqref{eq:constituents}.

Finally $A_3(X)=4X+3$ and $B_3^*(X)=4X+1$. Use Eisenstein at three
for the first polynomial after substitution and \eqref{eq:capelli}
for the second, noting $-1/4=-4(1/2)^4$ and $1/4=(1/2)^2$.
\end{proof}

For comparison, Bennett \cite[p.~318]{Bennett} considered
$g_n(N)=\sum_{j=0}^{2N-1}(-1)^j(2j+1)^n$ and observed that
no irreducible quadratic factor was known for $n\ge6$.
For odd $n$ the shift identity gives
$g_n(N)=-2^nNQ_n(2N+1/2)$. Thus for every odd $n\ge7$,
$g_n(N)/N$ is irreducible of degree $n-1$.
The centered sum in even degree involves the different shift
$E_n(X)-E_n(1/2)$.

\appendix
\section{The two finite verifications}\label{app:finite}
Neither verification is used for Theorem~\ref{thm:A} or
Theorem~\ref{thm:B}. For any odd prime $p$ the common first step
in $\F_p$ is to compute
\begin{equation}\label{eq:algorithm}
 e_0=1,\qquad
 e_j=-\frac12\sum_{i=0}^{j-1}\binom ji e_i\quad(1\le j\le n),
 \qquad E_n(X)=\sum_{j=0}^n\binom nj e_{n-j}X^j .
\end{equation}
Indeed $e_j=E_j(0)\bmod p$ by \eqref{eq:id}. In what follows
reductions of polynomials are denoted by the same letters.

\subsection*{Translated units}
In Theorem~\ref{thm:translated} the remaining cases are
$3\le n\le119$, $n\notin\{4,5\}$, and odd primes $n/2<p\le4n$
with $p\nmid n$. For each pair take $(a,b)=(3,2)$ for odd $n$
and $(2,1)$ for even $n$. Since $u=a-bx$ and $c_n=a+1$,
the necessary divisibility \eqref{eq:div} becomes
\begin{equation}\label{eq:test}
 Q_n(X)\mid Q_n'(X)K_p(X),\qquad
 K_p(X)=\frac{(a-bX)^p+(1+bX)^p-(a+1)}p\bmod p .
\end{equation}
The division by $p$ is performed over the integers first.
For each pair, compute $Q_n$ by \eqref{eq:algorithm} and
\eqref{eq:Q}. Form $K_p$ using
\[
 [X^0]K_p=\frac{a^p-a}{p}\bmod p,\qquad
 [X^j]K_p=\frac{b^j}{j}\bigl((-1)^{j-1}-a^{p-j}\bigr)
 \quad(1\le j<p).
\]
The first coefficient needs only $a^p\bmod p^2$. Take the remainder
of $Q_n'K_p$ upon division by $Q_n$.One can find no zero remainder
among the $2\,379$ even and $2\,394$ odd cases. This excludes
all $4\,773$ pairs.

\subsection*{The shifted polynomials}
For Theorem~\ref{thm:C} with $3\le n\le53$ odd, the following
primes give irreducible reductions. Each row lists the primes in
order of increasing $n$ in steps of two.
\begin{center}
\begin{tabular}{@{}c*{7}{r}@{}}
\toprule
$n$&\multicolumn{7}{c}{$p$ in the same order}\\
\midrule
$3,\ldots,15$ &3&3&11&47&41&109&11\\
$17,\ldots,29$ &11&307&29&19&7&97&37\\
$31,\ldots,43$ &1021&47&67&11&179&499&353\\
$45,\ldots,53$ &29&173&487&193&229&&\\
\bottomrule
\end{tabular}
\end{center}
For each pair, form $f=(E_n(X)-e_n)/X^2$ by \eqref{eq:algorithm}.
Start with $h=X$ and, for $k=1,\ldots,(n-3)/2$, replace $h$ by
$h^p\bmod f$ and check that $\gcd(f,h-X)=1$. One can check $325$ tests. Any proper factorization would have an irreducible
factor of degree $k\le(n-3)/2$, detected at step $k$ since it
divides $X^{p^k}-X$. This proves irreducibility, including the
linear case $n=3$ where no test is needed. Every monic rational
factor would retain its degree upon reduction by Gauss's lemma
over $\Z[1/2]$.

\end{document}